\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,90}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Sharp ray bounds for hidden left eigenvalues of quaternionic Hermitian matrices},pdfauthor={Mingon Kim}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\HH}{\mathbb H}
\newcommand{\OO}{\mathbb O}
\newcommand{\RR}{\mathbb R}
\newcommand{\ii}{\mathbf i}
\newcommand{\jj}{\mathbf j}
\newcommand{\ord}{\sigma_{\mathrm L}}
\newcommand{\hid}{\sigma_{\mathrm{hid}}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\barq}[1]{\overline{#1}}
\newcommand{\abs}[1]{\lvert #1\rvert}

\allowdisplaybreaks[1]
\title{\bfseries\LARGE Sharp ray bounds for hidden left eigenvalues\\[2pt]
of quaternionic Hermitian matrices}
\author{Mingon Kim}
\date{}
\begin{document}
\maketitle
\vspace{-2.5em}
\begin{center}\small Independent researcher, Busan, Republic of Korea\\
\href{https://orcid.org/0009-0004-3573-9929}{ORCID 0009-0004-3573-9929}
\end{center}
\begin{abstract}
A quaternion is a hidden left eigenvalue of a quaternionic matrix if it
admits a nonzero octonionic eigenvector but no nonzero quaternionic
eigenvector. We show that an $n$-by-$n$ quaternionic Hermitian matrix
has at most $\lfloor n/2\rfloor$ distinct hidden left eigenvalues on
any open ray from the real axis in a purely imaginary direction.
The same bound holds separately for ordinary left eigenvalues.
The proof uses a totally isotropic span of eigenvectors for a
skew-Hermitian form. For every $n\geq 3$ we construct a Hermitian
matrix with any prescribed list of $\lfloor n/2\rfloor$ positive radii
as its hidden spectrum on the positive imaginary coordinate ray and
with no ordinary left eigenvalues there. The construction uses two
involutions to separate the spectra of a matrix and its transpose.
In size three we give a division-free scalar test for all nonreal
hidden left eigenvalues, addressing a question of Shezifi and
Vishkautsan. The proofs are formalized in Lean~4.
\end{abstract}

\noindent\small\textbf{Keywords.} Quaternions, octonions, Hermitian matrices,
left eigenvalues, hidden eigenvalues, Lean.\\
\textbf{Mathematics Subject Classification (2020).} 15A18, 15B33, 17A75.
\normalsize
\section{Introduction}
A matrix over the quaternions can acquire a new quaternionic left
eigenvalue when the allowed eigenvectors are extended to the
octonions. Shezifi and Vishkautsan \cite[Example~6.12]{SV} exhibited
this phenomenon for a nonreal value and a Hermitian matrix of size three.
They asked for an explicit description of such values
\cite[Question~6.13(2)]{SV}. We give one in terms of two real
polynomial expressions in the matrix entries and the proposed
eigenvalue. We also prove a geometric restriction that holds in every
size and is sharp even when all the radii are specified in advance.

Write $\ord(M)$ for the set of $z\in\HH$ such that $Mx=zx$ for some
$0\ne x\in\HH^n$. Scalars on the left act entrywise.
Write $\hid(M)$ for the set of $z\in\HH\setminus\ord(M)$ satisfying the
same equation with $0\ne x\in\OO^n$. Throughout, $M^*$ is the conjugate
transpose and $M\tr$ the ordinary transpose. For $s\in\RR$ and a
nonzero $u\in\HH$ with $\bar u=-u$, put
\[
   L(s,u)=\{s+ru:r\in\RR,\ r>0\}.
\]
The direction is oriented. The point $s$ and the opposite ray are excluded.

\begin{theorem}[Ray bound]\label{thm:bound}
For $M=M^*\in M_n(\HH)$,
\[
  \#\bigl(\ord(M)\cap L(s,u)\bigr)\leq\lfloor n/2\rfloor,
  \qquad
  \#\bigl(\hid(M)\cap L(s,u)\bigr)\leq\lfloor n/2\rfloor .
\]
In particular, in size three there is at most one hidden value on
each such ray.
\end{theorem}

\begin{theorem}[Prescribed radii]\label{thm:sharp}
Suppose $n\geq3$, $m=\lfloor n/2\rfloor$, and $r_0,\ldots,r_{m-1}>0$.
There exists $M=M^*\in M_n(\HH)$ with
\[
 \ord(M)\cap L(0,\ii)=\varnothing,\qquad
 \hid(M)\cap L(0,\ii)=\{r_a\ii:0\leq a<m\}.
\]
Here $\ii,\jj$ denote the usual first two quaternion units.
\end{theorem}

Distinct radii attain the hidden bound. The statements count distinct
values on one ray at a time. They give no bound on the total size of
the spectrum. The real-spectrum problem of \cite[Question~6.13(1)]{SV}
is separate.

For background on octonionic eigenvalue equations see
\cite{DM,DMO}. Huang and So \cite{HS} determined the ordinary left
spectrum in size two. For size three, quaternionic characteristic
functions and elimination have been studied by Mac\'ias-Virg\'os and
Pereira-S\'aez \cite{MP}. Our use of elimination in Section~\ref{sec:test}
exploits the nonreal parameter to fix the first pivot and uses both
column orders to avoid a second pivot condition. The ray bound and
its converse construction do not require this elimination.

\section{Reduction and the ray bound}\label{sec:bound}
Use the Cayley--Dickson convention
$\OO=\HH\oplus\HH\ell$ in which $a(x+y\ell)=ax+(ya)\ell$
for $a,x,y\in\HH$. We recall the reduction underlying
\cite[Proposition~3.2 and Corollaries~3.5--3.6]{SV}.
For $M=M^*$ it reads
\begin{equation}\label{eq:criterion}
 z\in\hid(M)\quad\Longleftrightarrow\quad
 \bar z\in\ord(M\tr)\quad\text{and}\quad z\notin\ord(M).
\end{equation}
Indeed, a vector $x+y\ell$ must satisfy $Mx=zx$ and
$\sum_j y_j M_{ij}=y_i z$ for each $i$. When $z\notin\ord(M)$,
one must have $x=0$. Conjugating the second equation gives
$M\tr\bar y=\bar z\,\bar y$, since $\barq{M_{ij}}=M_{ji}$.
The steps are reversible, and conjugation preserves nonvanishing.

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
Choose any finite list of distinct positive parameters $r_1,\ldots,r_k$
with $s+r_a u\in\ord(M)$ and nonzero columns $X_a$ satisfying
$MX_a=(s+r_a u)X_a$. Hermitian symmetry gives
\[
  sX_a^*X_b+r_b X_a^*(uX_b)
  = X_a^* M X_b
  = (M X_a)^*X_b
  = sX_a^*X_b-r_a X_a^*(uX_b).
\]
Thus $X_a^*(uX_b)=0$ for every $a,b$, including $a=b$.
This is where using the same open ray matters.

The columns are right-linearly independent over $\HH$. Otherwise
take a relation $\sum_a X_a c_a=0$ of minimum nonempty support,
and choose $h$ in that support. Apply $M-(s+r_hu)I$ and cancel
left multiplication by $u$ to obtain
\[
  \sum_a X_a\bigl((r_a-r_h)c_a\bigr)=0 .
\]
The original support had at least two elements, and precisely the
term indexed by $h$ has disappeared, a contradiction.

Let $W$ be the right span of the columns. The identity above gives
$W\perp uW$ for the standard quaternionic inner product. Consequently
the real-linear map
\[
  \HH^k\oplus\HH^k\longrightarrow\HH^n,\qquad
  (c,d)\longmapsto\sum_a X_a c_a+u\sum_a X_a d_a
\]
is injective. Indeed, orthogonality forces both summands of a zero
image to vanish, and independence then forces $c=d=0$. Hence
$8k\leq4n$. This bounds every finite list. Finally $M\tr$ is
Hermitian, and \eqref{eq:criterion} takes hidden values on $L(s,u)$
to ordinary values of $M\tr$ on $L(s,-u)$.
\end{proof}

\section{Realizing the bound}\label{sec:construction}
We first arrange the desired radii in independent pairs of coordinates.
A change of basis will preserve the chosen axis while making the
transpose act as a permutation of the diagonal labels.

\subsection{Paired coordinates}
Let $f$ be an involution of a finite set $E$. For real families $d,b$
on $E$ with $b_{f(x)}=-b_x$, put
\begin{equation}\label{eq:blocks}
  C(f,d,b)_{xy}=d_x\delta_{xy}+b_x\jj\,\delta_{f(x),y}.
\end{equation}
This is Hermitian. In particular $b_x=0$ at a fixed point of $f$.

\begin{lemma}\label{lem:pair}
For $t\in\RR\setminus\{0\}$,
\[
 t\ii\in\ord(C(f,d,b))
 \quad\Longleftrightarrow\quad
 \exists x\in E\quad d_x=d_{f(x)},\qquad b_x^2=d_x^2+t^2.
\]
\end{lemma}
\begin{proof}
Choose a coordinate $x$ at which an eigenvector $v$ is nonzero.
Set $y=f(x)$. The two equations are
\[
 (d_x-t\ii)v_x+b_x\jj v_y=0,\qquad
 (d_y-t\ii)v_y-b_x\jj v_x=0 .
\]
Multiply the first on the left by $d_y+t\ii$ and use
$(d_y+t\ii)\jj=\jj(d_y-t\ii)$ to substitute the second. This gives
\[
 \bigl(d_x d_y+t^2-b_x^2+t(d_x-d_y)\ii\bigr)v_x=0.
\]
The real and imaginary parts of the coefficient must vanish. Conversely,
the two stated conditions force $b_x\ne0$, so $x\ne y$. Set
$v_x=b_x\jj$, $v_y=-(d_x+t\ii)$ and all remaining coordinates to zero.
The equations hold by $\ii\jj=-\jj\ii$ and $\jj^2=-1$.
\end{proof}

\subsection{An involution that separates the two spectra}
Let $p$ be a second involution of $E$, and write $(Pv)_x=v_{p(x)}$.
Put
\[
 \alpha=\frac{1+\ii}{2},\qquad \beta=\frac{1-\ii}{2},\qquad
 U=\alpha I+\beta P,\qquad V=\beta I+\alpha P .
\]
Since $\alpha^2+\beta^2=0$ and $\alpha\beta+\beta\alpha=1$,
we have $V=U^*$ and $UV=VU=I$. The matrix $A=UC(f,d,b)V$
is Hermitian. Because $U$ commutes with left multiplication by
$t\ii$, applying $U$ to a vector and using its inverse gives
\begin{equation}\label{eq:axis}
 t\ii\in\ord(A)\quad\Longleftrightarrow\quad
 t\ii\in\ord(C(f,d,b)).
\end{equation}
This argument uses the specified axis. General quaternionic changes
of basis need not preserve a left eigenvalue.

\begin{lemma}\label{lem:flip}
With the notation above,
\begin{equation}\label{eq:flip}
 A\tr=U C(f,d\circ p,-b)V .
\end{equation}
\end{lemma}
\begin{proof}
Hermitian symmetry identifies $A\tr$ with the entrywise conjugate
of $A$. Write $C=D+B$ with $D=\operatorname{diag}(d)$ and $B$
the second term of \eqref{eq:blocks}. All entries of $UDV$ lie in
$\RR+\RR\ii$. Its entrywise conjugate is $VDU=U(PDP)V$,
since $UP=V$ and $PV=U$. Here $PDP$ has diagonal $d\circ p$.
Every entry of $UBV$ lies in the real span of $\jj$ and $\ii\jj$,
because this plane is preserved by multiplication on either side by
$\alpha$ or $\beta$. Entrywise conjugation therefore negates $UBV$.
Adding these identities proves \eqref{eq:flip}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
We choose labels so that
\begin{equation}\label{eq:separation}
  d_x=d_{f(x)}\quad\text{for every }x,\qquad
  d_{p(x)}\ne d_{p(f(x))}\quad\text{whenever }b_x\ne0 .
\end{equation}
Take $M=A\tr$. On applying Lemma~\ref{lem:pair} to the right side of
\eqref{eq:flip} via \eqref{eq:axis}, the permuted labels exclude
every ordinary value $t\ii$ of $M$ for $t>0$. For such $t$,
\eqref{eq:criterion} and \eqref{eq:axis} give
\begin{align}
 t\ii\in\hid(M)
 &\ \Longleftrightarrow\ -t\ii\in\ord(A) \notag\\
 &\ \Longleftrightarrow\ b_x^2=d_x^2+t^2
                  \quad\text{for some }x\in E. \label{eq:radii}
\end{align}

For $n=3$, on $\{0,1,2\}$ take
\[
 f=(0\ 1),\qquad p=(1\ 2),\qquad
 d=(0,0,1),\qquad b=(r_0,-r_0,0).
\]
The two paired labels agree before permutation and differ afterwards.
Equation~\eqref{eq:radii} selects just $r_0$.

For $m\geq2$ take two copies of $\mathbb Z/m\mathbb Z$ and
$n-2m$ further points. Write the copies as $(a,+)$ and $(a,-)$.
The involution $f$ exchanges the two copies at each $a$, and
\[
 p(a,+)=(-a,+),\qquad p(a,-)=(1-a,-).
\]
Let $h(a)$ be the real number given by the representative of $a$ in
$\{0,\ldots,m-1\}$, and index the radii by these representatives.
Choose
\[
 d_{(a,\pm)}=h(a),\qquad
 b_{(a,\pm)}=\pm\sqrt{h(a)^2+r_a^2}.
\]
Any further point is fixed by both involutions and has $d_x=b_x=0$.
The residues $-a$ and $1-a$ are distinct, so \eqref{eq:separation}
holds. For $t>0$, equation~\eqref{eq:radii} now selects exactly the
given radii. Relabelling the coordinates finishes the construction.
\end{proof}

\section{A scalar description in size three}\label{sec:test}
The following test uses no divisions or auxiliary eigenvectors.
For $a,b,c,d\in\HH$ define
\[
  F(a,b,c,d)=d\,\abs{a}^2-c(\bar a b),
  \qquad \abs{a}^2=\bar a a.
\]

\begin{lemma}\label{lem:minor}
The matrix $\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
has a nonzero right kernel vector if and only if
$F(a,b,c,d)=F(b,a,d,c)=0$.
\end{lemma}
\begin{proof}
Suppose $ax+by=cx+dy=0$ with $(x,y)\ne(0,0)$.
If $y\ne0$, then
\[
  F(a,b,c,d)y=-cx\abs a^2+c(\bar a a)x=0.
\]
If $y=0$, then $a=c=0$, so the first expression again vanishes.
Interchange the columns to obtain the second equality.

Conversely, if $a\ne0$ the vector $(-\bar a b,\abs a^2)\tr$
is a nonzero kernel vector by the first equality. If $b\ne0$
use the second equality and interchange the coordinates. When
$a=b=0$, the second row alone remains. Use $(1,0)\tr$ if $c=0$
and $(-c^{-1}d,1)\tr$ otherwise.
\end{proof}

For $M\in M_3(\HH)$ and $z\in\HH$ form
\[
  M-zI=\begin{pmatrix}p&b&c\\d&e&f\\g&h&k\end{pmatrix},
  \qquad
  \begin{pmatrix}a'&b'\\c'&d'\end{pmatrix}
  =
  \begin{pmatrix}
   F(p,b,d,e)&F(p,c,d,f)\\
   F(p,b,g,h)&F(p,c,g,k)
  \end{pmatrix}.
\]
Define the real polynomial in the real coordinates of $M$ and $z$
\[
 R_M(z)=\abs{F(a',b',c',d')}^2+
         \abs{F(b',a',d',c')}^2.
\]

\begin{theorem}\label{thm:test}
If $M=M^*\in M_3(\HH)$ and $z\notin\RR$, then
\[
  z\in\hid(M)\quad\Longleftrightarrow\quad
       R_{M\tr}(\bar z)=0<R_M(z).
\]
\end{theorem}
\begin{proof}
Since the diagonal of $M$ is real, $p\ne0$. For a kernel vector
$(x,y,w)\tr$ of $M-zI$, the first equation yields
$\abs p^2 x=-\bar p(by+cw)$. Multiply the last two equations by
$\abs p^2$ and substitute. The resulting matrix is precisely the
primed matrix above, acting on $(y,w)\tr$. A nonzero original vector
has $(y,w)\ne(0,0)$. Conversely, any nonzero vector $(y,w)\tr$
in the reduced kernel lifts to the nonzero vector
\[
 \bigl(-\bar p(by+cw),\ \abs p^2 y,\ \abs p^2 w\bigr)\tr
\]
in the original kernel. Lemma~\ref{lem:minor} and the nonnegativity
of the two squares show that $z\in\ord(M)$ if and only if
$R_M(z)=0$. Apply this equivalence also to $M\tr,\bar z$ and use
\eqref{eq:criterion}.
\end{proof}

Thus on a given ray one can substitute $z=s+ru$ in the two
expressions and retain the positive real parameters satisfying the
equality and the strict inequality. Theorem~\ref{thm:bound} guarantees
at most one such parameter. This describes the nonreal hidden set
by a membership test rather than by a parametrization of its components.

\section*{Formal verification and authorship}
The companion file \texttt{HiddenRays.lean} uses Lean 4.19.0 with
Mathlib v4.19.0. Its definition \texttt{Hidden.Extended} represents
the octonionic equation by its two quaternionic components. Only
left multiplication by elements of the embedded $\HH$ is needed.
The following names are in the namespace \texttt{Hidden}.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
Reduction \eqref{eq:criterion} & \texttt{criterion}\\
Theorem~\ref{thm:bound} & \texttt{ordinary\_bound}, \texttt{hidden\_bound}, \texttt{three\_unique}\\
Lemmas~\ref{lem:pair} and~\ref{lem:flip} & \texttt{block\_value}, \texttt{twist}\\
Theorem~\ref{thm:sharp} & \texttt{prescription}, \texttt{all\_sizes}\\
Lemma~\ref{lem:minor} and Theorem~\ref{thm:test} & \texttt{two\_rows}, \texttt{reduce\_three}, \texttt{explicit\_hidden}
\end{tabular}
\end{center}
The source includes axiom reports for the principal results and
supporting lemmas. Only propositional extensionality, classical choice
and quotient soundness occur in those reports.

\smallskip
\noindent\textbf{Contributions and AI use.}
Mingon Kim initiated this project and required formal verification
before dissemination. OpenAI Codex selected the specific problem,
searched the literature, developed the proofs, wrote the Lean code,
ran the checks and drafted the manuscript. Lean checked the formal
statements. Literature coverage and the correspondence between these
statements and the mathematical question require separate assessment.

\end{document}